\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.46in,textheight=9.18in,centering,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\usepackage[unicode,hidelinks,
  pdfauthor={Peiwei Wu and Qian Peng},
  pdftitle={Full Schmidt Number for PPT States with One Qutrit}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\MP}{M_{\mathrm{PPT}}}
\newcommand{\sites}{\mathcal S}
\newcommand{\cols}{\mathcal P}
\newcommand{\cent}{\mathcal O}
\newcommand{\inside}{\mathcal I}
\newcommand{\bdry}{\mathcal B}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}}
\DeclareMathOperator{\SN}{SN}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\lcm}{lcm}
\title{\vspace{-2.1em}\bfseries Full Schmidt Number for PPT States\\[2pt] with One Qutrit}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}}}
\date{December 26, 2026}

\begin{document}
\maketitle\vspace{-1.35em}

\begin{abstract}
We prove that $\MP(3,n)=3$ for every $n\ge 1524$ by constructing an explicit
rational state $\rho$ with positive partial transpose on
$\C^3\otimes\C^{1524}$ and a rational $2$-block-positive witness $W$
with $\Tr(W\rho)<0$, yielding a $2$-positive indecomposable map
$M_3\to M_{1524}$. This answers a question of Krebs and Gachechiladze.
Product vectors span the range of $\rho$, but no ensemble of vectors of
Schmidt rank at most two can reproduce its weights. A single linear
relation among three rows gives a recurrence on each of 127 overlapping
hexagons. We bound the mass on the six inner sites by boundary mass.
Varying the weights between cells lets us count each shared site at most
once, with a controlled error.
\end{abstract}

\section{Introduction}

Can a state with positive partial transpose force every pure-state
decomposition to contain a vector of Schmidt rank three when one system
is a qutrit? For two qutrits the answer is
negative by Yang, Leung and Tang~\cite{YLT}. Krebs and
Gachechiladze~\cite[p.~2 of the preprint]{KG} constructed examples of
Schmidt number three in $5\times5$ and $4\times12$ and asked whether
the same Schmidt number occurs in $3\times n$ for some $n$. We show that it does.

We work over $\C$ and write $M_d$ for the algebra of $d\times d$ matrices.
The vector $\ket{X}=\sum_{i,p}X_{ip}\ket{i,p}$ associated with a matrix
$X$ has Schmidt rank $\rank X$. The Schmidt number $\SN(S)$ of a positive
semidefinite operator $S$ is the least $k$ for which $S$ is a finite sum
of operators $\ket{X}\bra{X}$ with $\rank X\le k$~\cite{TH}. We set
$\SN(0)=0$. Write $\Gamma$ for transposition on the first factor.
A state is a positive semidefinite operator of trace one, and is PPT if
its partial transpose is positive semidefinite. Let $\MP(d,n)$ denote the
largest Schmidt number of a PPT state on $\C^d\otimes\C^n$.

\begin{theorem}\label{thm:main}
For every $n\ge1524$ we have $\MP(3,n)=3$.
In dimension $3\times1524$ there are an integer matrix $R\succeq0$ and a
rational symmetric matrix $W$ such that
\[
 R^\Gamma\succeq0,\qquad \rank R=1603,\qquad \rank R^\Gamma=2286,
 \qquad \Tr(WR)=-\frac{21197}{10000}.
\]
For every complex $3\times1524$ matrix $X$ of rank at most two,
\begin{equation}\label{eq:margin}
  \bra{X}W\ket{X}\ \ge\ \frac{\norm{X}_F^2}{60000\cdot 10^{4368}} .
\end{equation}
Thus $\rho=R/\Tr R$ has Schmidt number three, and $W$ is the Choi matrix
of a $2$-positive indecomposable map $M_3\to M_{1524}$.
\end{theorem}

\subsection{The last unit of Schmidt number}

Huber, Lami, Lancien and M\"uller-Hermes~\cite{HLLM} constructed PPT states
of Schmidt number at least $\lceil(d-1)/4\rceil$ in $d\times d$.
For $2\le d\le n$, they also proved the upper bound $d-1$ for states
invariant under partial transpose on the smaller factor and for absolutely
PPT states, i.e., states that remain PPT under every global unitary
conjugation \cite[Theorems V.3 and V.4 of the preprint]{HLLM}.
Ordinary PPT imposes neither condition.

For general PPT states, Johnston and Lovitz~\cite[Theorem~1 and Corollary~3]{JL}
obtained the lower bound
\[
 \MP(d,n)\ \ge\
 \left\lceil\frac{n+d-\sqrt{(n-d)^2+4(n+d-1)}}{2}\right\rceil
 \qquad(2\le d\le n).
\]
This gives $d-1$ once $n\ge3d-4$. The radicand exceeds $(n-d+2)^2$
by $8(d-1)$, so even as $n$ grows the displayed guarantee never reaches
$d$. With one qutrit it gives two for every $n\ge5$.
Theorem~\ref{thm:main} supplies the missing unit for $n\ge1524$.
We do not determine the least such $n$.

\paragraph{Why a qutrit suffices.}
For fixed $n\ge3$, Chen, Yang and Tang's projection
theorem~\cite[Lemma~15(i),(iii) of the preprint]{CYT} gives
\begin{equation}\label{eq:projection}
 \MP(d,n)=d\ \text{for some }3\le d\le n
 \quad\Longleftrightarrow\quad \MP(3,n)=3 .
\end{equation}
See also~\cite{KGext}. We give the factorization proof of~\cite[Appendix~A]{Zhang}
for compression to three rows.
Take a rank-three orthogonal projection $P$ on the first factor and set
$L=P\otimes I$. Write $S=AA^*$ and $LSL=BB^*$, choosing columns of
$B$ of Schmidt rank at most $\SN(LSL)$. After padding by zero columns,
$LA$ and $B$ have identical row Gram matrices, so $B=LAU$ for some
unitary $U$. Each column of $AU$ differs from its projection by a vector
supported on the discarded $d-3$ rows in an adapted basis. Hence
$\SN(S)\le\SN(LSL)+d-3$. If $\SN(S)=d$, the compression has Schmidt
number three. It preserves PPT by congruence with $\bar P\otimes I$
after partial transposition. Normalize the compression to obtain a
state. The converse takes $d=3$.

The same argument applied to a state of Schmidt number three in
$4\times n$ guarantees only two after projection. This applies to the
$4\times5$ construction in~\cite{KGext} and to Singh's $4\times4$
example~\cite{Singh}. Embedding our example into a square
system of local dimension $1524$ leaves its Schmidt number equal to three.

\subsection{The obstruction to a positive decomposition}\label{sec:obstruction}

We write $R=VV^*$ with $V$ injective. In any decomposition
$R=\sum_\ell\ket{X_\ell}\bra{X_\ell}$, each $\ket{X_\ell}$ belongs to
$\ran V$, since it is orthogonal to $\ker R$. Write
$\ket{X_\ell}=Vy_\ell$. Applying a left inverse of $V$ and its adjoint gives
\begin{equation}\label{eq:weights}
 \sum_\ell y_\ell y_\ell^*=I,\qquad
 \sum_\ell |y_{\ell,s}|^2=1\quad\text{for every coordinate }s .
\end{equation}
Suppose $H$ is diagonal and $y^*Hy\ge0$ whenever $\rank(Vy)\le2$.
If every $X_\ell$ has rank at most two, then
$\Tr H=\sum_\ell y_\ell^*Hy_\ell\ge0$. We construct such an $H$ with
negative trace even though product vectors span $\ran V$.
See~\cite[Sec.~IV]{Neko} for the general limitation of range tests.

Each column of $Vy$ reads three weighted values on a lattice triangle.
Rank at most two forces the \emph{same} relation on every column.
On one hexagon this bounds the mass on six inner sites by the mass
on twelve boundary sites. To obtain negative trace, we overlap the
hexagons to give 762 inner sites and only 714 distinct boundary sites.
We choose the weights so that two neighboring hexagons can never both
need their shared side, up to an explicitly bounded error.

\section{The state and its partial transpose}\label{sec:state}

\subsection{Hexagons and heights}

For $s=(s_1,s_2)\in\Z^2$ put
\[
 (h_0(s),h_1(s),h_2(s))=(-s_1-s_2,s_1,s_2),\qquad
 |s|_H=\max_i|h_i(s)|,\qquad J_r=\{s:|s|_H\le r\}.
\]
Let $e_0=(0,0)$, $e_1=(1,0)$ and $e_2=(0,1)$. One cell consists of
$J=J_2$, with inner ring $I=J_1\setminus\{0\}$ and boundary $B=J_2\setminus J_1$.
Its triangles have vertices $p+e_i$, $0\le i\le2$, with
\[
 U=\{p\in J:p+e_1,p+e_2\in J\}.
\]
Translate this cell to the centers
\[
 C=\{(2a+4b,2a-2b):(a,b)\in J_6\},\qquad
 \cols=\bigcup_{c\in C}(c+U),\qquad \sites=\bigcup_{c\in C}(c+J).
\]
The elements of $\cols$ index matrix columns. The elements of $\sites$
index the coefficients of a vector $y$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\def\hexagon{(-2,0)--(-2,2)--(0,2)--(2,0)--(2,-2)--(0,-2)--cycle}
\def\ringsites{-1/0,-1/1,0/1,1/0,1/-1,0/-1}
\def\boundarysites{-2/0,-2/1,-2/2,-1/2,0/2,1/1,2/0,2/-1,2/-2,1/-2,0/-2,-1/-1}
\newcommand{\drawsites}{%
  \foreach \u/\v in \boundarysites
    \draw[draw=black,fill=white,line width=.72pt] (\u,\v) circle[radius=1.8pt];
  \foreach \u/\v in \ringsites
    \fill[black] (\u,\v) circle[radius=2.15pt];
  \fill[black] (0,0) ++(-1.9pt,-1.9pt) rectangle ++(3.8pt,3.8pt);}
\begin{scope}[x={(1.02cm,0cm)},y={(.51cm,.88335cm)}]
 \draw[black,fill=white,line width=.65pt] \hexagon;
 \foreach \t in {.12,.24,.36,.48,.60,.72,.84,.96}
   \draw[line width=.32pt] (0,\t)--(\t,0);
 \draw[line width=.8pt] (0,0)--(1,0)--(0,1)--cycle;
 \draw[black,line width=.7pt] (-2,1)--(1,1) (-2,0)--(2,0) (-1,-1)--(2,-1);
 \drawsites
 \node[anchor=east] at (-2.14,0) {$s_2=0$};
 \node[anchor=north east] at (-.02,-.02) {$0$};
 \node[anchor=north west] at (1,0) {$e_1$};
 \node[anchor=south west] at (0,1) {$e_2$};
\end{scope}
\begin{scope}[shift={(5.4cm,.60cm)},x={(.718cm,0cm)},y={(.359cm,.62181cm)}]
 \draw[black,fill=white,line width=.65pt] \hexagon;
 \begin{scope}[shift={(4,-2)}]
   \draw[black,fill=white,line width=.65pt] \hexagon;
   \drawsites
   \node[anchor=north] at (0,-.08) {$c'$};
 \end{scope}
 \drawsites
 \node[anchor=north] at (0,-.08) {$c$};
 \draw[black,line width=1.45pt] (2,-2)--(2,0);
 \foreach \v in {-2,-1,0}
   \draw[black,fill=white,line width=1.12pt] (2,\v) circle[radius=2.1pt];
 \draw[black,line width=.6pt] (2.09,.06)--(2.15,.84)--(2.62,.84)
     node[anchor=west,text=black] {$s_1=2$};
\end{scope}
\end{tikzpicture}
\caption{A cell and a shared side. The six filled circles form $I$ and the
open circles form $B$. On the left the hatched triangle gives one column.
The three horizontal segments are used when the third coefficient of the
row relation vanishes. On the right $c=(0,0)$ and $c'=(4,-2)$.}
\label{fig:cells}
\end{figure}

For $c=(2a+4b,2a-2b)$ define a slope $g_c$ and a height $F$ by
\begin{equation}\label{eq:height}
 g_c=(a+b,a),\qquad F_c(s)=g_c\cdot s-2(a^2+ab+b^2),\qquad
 F(s)=\max_{c\in C} F_c(s).
\end{equation}
The geometric reason for these choices is that, with
$Q(s)=s_1^2+s_1s_2+s_2^2$,
\[
 6F_c(s)=Q(s)-Q(s-c).
\]
Thus a center nearest to $s$ in the norm $\sqrt Q$ gives its height.

\begin{lemma}\label{lem:cells}
On $c+J$ we have $F=F_c$. If $s$ belongs to two distinct cells, their
centers can be ordered as $c,c'$ so that for some $j\in\{0,1,2\}$ and
some constant $\lambda$,
\begin{equation}\label{eq:boost}
 (g_{c'}-g_c)\cdot e_i=\lambda+\one_{\{i=j\}}\quad(0\le i\le2),
 \qquad h_j(s-c)=2,\quad h_j(s-c')=-2 .
\end{equation}
\end{lemma}

\begin{proof}
For $t\in J$ we have $Q(t)\le4$ by inspection of the six vertices
and convexity. For distinct centers, $Q(c'-c)=12Q(a'-a,b'-b)$.
If this exceeds 12 it is at least 24, so the triangle inequality gives
$\sqrt{Q(s-c')}>2$ for $s\in c+J$.
The remaining displacements are
$\pm(2,2),\pm(4,-2),\pm(-2,4)$. Choose the signs so that the three
displacements are $(-2,-2),(4,-2),(-2,4)$, respectively. Their slope
differences are $(-1,-1),(1,0),(0,1)$, the linear forms $h_0,h_1,h_2$.
In these orientations
\[
 F_{c'}(s)-F_c(s)=h_j(s-c)-2=h_j(s-c')+2 .
\]
Hence $F_c\ge F_{c'}$ on the first cell and $F_{c'}\ge F_c$ on the second.
Equality holds at a shared site, giving~\eqref{eq:boost}.
\end{proof}

Only boundary sites can be shared. Denote the unions of centers, inner
rings and boundaries by $\cent,\inside,\bdry$, respectively. No two cells
share a triangle, since $h_j$ varies across its three vertices for every
$j$. The finite counts are
\begin{equation}\label{eq:counts}
\begin{gathered}
 |C|=127,\quad |J|=19,\quad |U|=12,\quad |\cols|=1524,\\
 (|\cent|,|\inside|,|\bdry|)=(127,762,714),\qquad |\sites|=1603,
 \qquad 0\le F(s)\le84\quad(s\in\sites).
\end{gathered}
\end{equation}
For a direct enumeration, loop over $(a,b)\in J_6$ and $t\in J$.
Insert $c+t$ in the set indexed by $|t|_H$ and record $F_c(c+t)$.
Taking cardinalities after insertion counts each site once. The lower
bound on $F$ also follows from $F_0=0$.

\subsection{The operator and its range}

Fix $T=10^{26}$. Define $V:\C^{\sites}\to\C^3\otimes\C^{\cols}$ and $R$ by
\begin{equation}\label{eq:state}
 (Vy)_{i,p}=T^{F(p+e_i)}y_{p+e_i},\qquad
 R=VV^*,\qquad N=\Tr R,\qquad \rho=R/N .
\end{equation}
The coordinates $(i,p)$ with $p+e_i=s$ form a group of size $d_s$.
Each site occurs, since $\bigcup_i(U+e_i)=J$, and $d_s\le3$.
The columns of $V$ are nonzero and have disjoint supports. Consequently
$R$ is an integer positive semidefinite matrix of rank $1603$, and
\begin{equation}\label{eq:sizes}
 V^*V=\diag(d_s t_s)_{s\in\sites},\qquad
 t_s=T^{2F(s)},\qquad N=\sum_{s\in\sites} d_s t_s>0 .
\end{equation}

To see that product vectors span $\ran R$, take $z_1,z_2\ne0$ and write
$z^s=z_1^{s_1}z_2^{s_2}$. With $y_s=T^{-F(s)}z^s$ we get
$(Vy)_{i,p}=z^{e_i}z^p$, a rank-one matrix. The vectors $y$ so obtained
span $\C^{\sites}$ because distinct Laurent monomials are linearly
independent. This explains the need for the weight constraint~\eqref{eq:weights}.

\subsection{The partial transpose}

The $(i,p),(j,q)$ entry of $R^\Gamma$ vanishes unless
$p+e_j=q+e_i$, or equivalently $p-e_i=q-e_j$. Thus we may group indices
by $z=p-e_i$. Within such a block, the rows are indexed by
$D_z=\{i:z+e_i\in\cols\}$ and the entries are $T^{2F(z+e_i+e_j)}$.
Diagonal congruence by $\diag(T^{-F(z+2e_i)})_{i\in D_z}$ gives a matrix
with diagonal one and off-diagonal entries $T^{-\Delta_{ij}}$, where
\[
 \Delta_{ij}=F(z+2e_i)+F(z+2e_j)-2F(z+e_i+e_j).
\]
Inserting $i$ in the list at $p-e_i$ once for every $(i,p)$ and sorting
the gaps for unordered pairs in each list gives the following counts.
\begin{center}
\begin{tabular}{cccc}
\toprule
Block size & Gaps & Number of blocks & Rank per block\\
\midrule
1 & none & 78 & 1\\
2 & $0$ & 78 & 1\\
3 & $0,0,0$ & 762 & 1\\
3 & $0,1,1$ & 684 & 2\\
\bottomrule
\end{tabular}
\end{center}
These blocks account for all $4572$ coordinates. The first three types
are all-ones matrices. The last is the Gram matrix of two copies of a
unit vector and a third unit vector with inner product $T^{-1}$ with
each copy. We conclude that $R^\Gamma\succeq0$ and
$\rank R^\Gamma=78+78+762+2\cdot684=2286$.

\section{A boundary estimate for one hexagon}\label{sec:local}

For a set $A$ of sites write $m_A(u)=\sum_{s\in A}|u_s|^2$.
We need a constant $\alpha$ large enough that
$\alpha|\inside|>|\bdry|$. We take $\alpha=94/100$, for which
$\alpha\cdot762=716.28$. The following estimate also specifies exactly
which sides can be omitted when a coefficient vanishes.

\begin{lemma}\label{lem:local}
Suppose $a=(a_0,a_1,a_2)\in\C^3\setminus\{0\}$ and $u\in\C^J$ satisfy
\begin{equation}\label{eq:relation}
 \sum_{i=0}^2 a_i u_{p+e_i}=0 \qquad(p\in U).
\end{equation}
Define $B(a)$ by
\[
 B(a)=
 \begin{cases}
 B & \text{if all three coefficients are nonzero},\\
 \{s\in B: |h_j(s)|<2\} & \text{if only $a_j$ is zero},\\
 \varnothing & \text{if only one coefficient is nonzero}.
 \end{cases}
\]
Then $\alpha m_I(u)\le m_{B(a)}(u)$.
\end{lemma}

\begin{proof}
We may permute the three coefficients. Indeed, for a permutation $\sigma$
of $\{0,1,2\}$ let $L$ be the linear map determined by
$Le_i=e_{\sigma(i)}-e_{\sigma(0)}$. Then $h_{\sigma(i)}(Ls)=h_i(s)$,
and $L$ maps the vertices of the triangle at $p$ to those of the
triangle at $Lp-e_{\sigma(0)}$, in the prescribed order. This preserves
the rings and transforms the omitted sides accordingly.

If only $a_0$ is nonzero, $u$ vanishes on $U\supset I$.
If only $a_2$ vanishes, consider the three horizontal segments in
Figure~\ref{fig:cells}. Each consecutive pair is $p,p+e_1$ with $p\in U$.
The squared moduli along each segment are a geometric progression with
ratio $r=|a_0/a_1|^2$. The segments have $4,5,4$ sites, respectively.
The two sites just inside the endpoints on each segment are precisely its
sites in $I$. For $k=3,4$,
\[
 1+r^k-r-r^{k-1}=(1-r)(1-r^{k-1})\ge0 .
\]
The endpoints together form $B(a)$, giving the estimate even with
constant one.

For three nonzero coefficients put a coefficient of largest modulus at
index zero. Divide by $a_0$ and write $a_j/a_0=x_j e^{\mathrm i\theta_j}$
for $j=1,2$. Replacing $u_s$ by
$e^{\mathrm i(s_1\theta_1+s_2\theta_2)}u_s$ preserves all masses and
reduces~\eqref{eq:relation} to
\begin{equation}\label{eq:real}
 u_p=-x u_{p+e_1}-y u_{p+e_2},\qquad (x,y)=(x_1,x_2)\in[0,1]^2 .
\end{equation}
The seven free variables are indexed by $A=J\setminus U$.
We use the ordering
\[
 (2,-2),\quad (-2,2),\quad (2,-1),\quad (-1,2),\quad
 (2,0),\quad (1,1),\quad (0,2).
\]
Specifying the values $v=(u_b)_{b\in A}$ determines the solution
by descending induction on $p_1+p_2$. For $b\in A$ set
\[
 d_{sb}=\one_{\{s=b\}}\quad(s\in A),\qquad
 d_{pb}=-d_{p+e_1,b}-d_{p+e_2,b}\quad(p\in U).
\]
Then $u=K(x,y)v$, where
\begin{equation}\label{eq:kernel}
 K_{sb}(x,y)=d_{sb}\,x^{b_1-s_1}y^{b_2-s_2}.
\end{equation}
A zero coefficient means a zero entry. Every path from $s$ to $b$
in the recurrence uses the same numbers of the two positive steps,
so the exponents of every nonzero term are nonnegative.

Set $\omega_s=100$ on $B$, $-94$ on $I$ and $0$ at the origin. We obtain
\begin{equation}\label{eq:gram}
 \begin{aligned}
 G(x,y)&=K(x,y)^{\mathsf T}\diag(\omega_s)K(x,y)
        =\sum_{i,j=0}^8 G_{ij}x^iy^j,\\
 v^*G(x,y)v&=100m_B(u)-94m_I(u).
 \end{aligned}
\end{equation}
Each coordinate varies by at most four on $J$, giving the degree
bounds. Appendix~\ref{sec:bernstein} proves that $G(x,y)$ is positive
definite on the entire closed square by expressing it locally as a convex
combination of positive definite matrices. Since $G$ is real symmetric,
this also gives the required inequality for complex $v$.
\end{proof}

When the coefficients are all nonzero, Lemma~\ref{lem:local} may use
the whole boundary. To exploit the two-term estimate we will discard
small coefficients. The next lemma bounds the cost of doing this.

\begin{lemma}\label{lem:repair}
Let $\max_i|a_i|=1$ and let $u\in\C^J$ satisfy $\norm{u}\le Y$ and
$\big|\sum_i a_i u_{p+e_i}\big|\le r$ for every $p\in U$. Then
\begin{equation}\label{eq:repair}
 m_{B(a)}(u)-\alpha m_I(u)\ge -200Yr-10000r^2 .
\end{equation}
\end{lemma}

\begin{proof}
Permute the coefficients so that $|a_0|=1$. Keep the seven free values
fixed and solve~\eqref{eq:relation} exactly for $u'$ in descending order
of $p_1+p_2$. At each pivot the error is at most $r$ plus the errors at
the two successors, since $|a_j/a_0|\le1$. The pivot levels are
$1,0,-1,-2$, so no error exceeds $(1+2+4+8)r=15r$. Thus
$\norm{u-u'}\le15\sqrt{19}\,r<100r$ for $r>0$, and $u=u'$ if $r=0$.
The diagonal form on the left of~\eqref{eq:repair} has operator norm at
most one. Its value at $u'$ is nonnegative by Lemma~\ref{lem:local},
and its change is bounded by $2\norm{u}\norm{u'-u}+\norm{u'-u}^2$.
\end{proof}

\section{One row relation for all cells}\label{sec:sum}

To obtain a witness on the whole tensor product, we allow $\ket{X}$ to
lie outside $\ran V$. Write
\begin{equation}\label{eq:orth}
 V^+=(V^*V)^{-1}V^*,\qquad y=V^+\ket{X},\qquad
 \ket{X}=Vy+D,\qquad Y=\norm y,\qquad E=\norm D .
\end{equation}
Here $D\perp\ran V$ and the vector norm agrees with the Frobenius norm
under our matrix identification. Fix $\eta=10^{-12}$.

\begin{proposition}\label{prop:sum}
If $\rank X\le2$, then, with $r=2E+2\eta Y$,
\begin{equation}\label{eq:sum}
 m_{\bdry}(y)-\alpha m_{\inside}(y)\ge -127(200Yr+10000r^2).
\end{equation}
\end{proposition}

\begin{proof}
Choose $\xi\in\C^3$ with $\max_i|\xi_i|=1$ and
$\sum_i\xi_i X_{i,p}=0$ for all $p\in\cols$. For $c\in C$ put
\[
 M_c=\max_i|\xi_i|T^{g_c\cdot e_i},\qquad
 b_{c,i}=\xi_i T^{g_c\cdot e_i}/M_c.
\]
For $p\in c+U$, Lemma~\ref{lem:cells} gives
$F(p+e_i)=F_c(p)+g_c\cdot e_i$. Substituting~\eqref{eq:state}
and~\eqref{eq:orth} in the row relation yields
\begin{equation}\label{eq:approx}
 \left|\sum_i b_{c,i}y_{p+e_i}\right|
 =\frac{|\sum_i\xi_i D_{i,p}|}{T^{F_c(p)}M_c}\le 2E.
\end{equation}
Indeed the numerator is at most $\sqrt3 E$, and the denominator is
$\max_i |\xi_i|T^{F(p+e_i)}\ge1$ by~\eqref{eq:counts}.

Replace each $b_{c,i}$ of modulus less than $\eta$ by zero to obtain
$a_c$. Some entry retains modulus one, so at most two entries change.
The left side of~\eqref{eq:approx} with $a_c$ in place of $b_c$ is
at most $r$. Apply Lemma~\ref{lem:repair} to $u_t=y_{c+t}$ on each cell.
We claim that the sets $c+B(a_c)$ are pairwise disjoint.

Take a shared site $s$ and order the two centers as in~\eqref{eq:boost}.
Since the same $\xi$ was used for both cells, $b_{c'}$ is obtained from
$b_c$ by multiplying its $j$th entry by $T$ and dividing all entries by
the new maximum modulus. For example, across the side $s_1=2$ in
Figure~\ref{fig:cells} this changes $(b_0,b_1,b_2)$ to a multiple of
$(b_0,Tb_1,b_2)$. There are two possibilities.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item If $|b_{c,j}|<\eta$, then $a_{c,j}=0$. Since $h_j(s-c)=2$,
the definition of $B(a_c)$ excludes $s-c$.
\item If $|b_{c,j}|\ge\eta$, the two other entries at $c'$ have modulus
at most $(T\eta)^{-1}<\eta$. Thus $B(a_{c'})=\varnothing$.
\end{itemize}
This comparison applies to every pair, including pairs at a vertex
shared by three cells. Each inner site occurs exactly once.
Summing~\eqref{eq:repair} over all 127 cells and adding the nonnegative
mass at unused boundary sites proves~\eqref{eq:sum}.
\end{proof}

\section{The witness and the positive map}\label{sec:witness}

The difference of masses in~\eqref{eq:sum} has negative trace in the
$y$ coordinates. We can therefore add a small positive multiple of
$\norm y^2$ and still detect the state. To control $D$ we add a multiple
of the orthogonal projection onto $(\ran V)^\perp$, as in the witness
construction of Singh~\cite[Eq.~(27)]{Singh}. Set
\[
 \delta=10^{-4},\qquad \mu=10^{15},\qquad
 w_s=\one_{\bdry}(s)-\alpha\one_{\inside}(s)+\delta .
\]
Our witness is
\begin{equation}\label{eq:W}
 W=(V^+)^*\diag(w_s)V^+ +\mu(I-VV^+).
\end{equation}
For an entrywise formula let $J^{\rm all}_d$ be the $d\times d$
all-ones matrix. In the grouping of~\eqref{eq:sizes} both matrices are
block diagonal, with blocks
\begin{equation}\label{eq:entries}
 R_s=t_s J^{\rm all}_{d_s},\qquad
 W_s=\mu I_{d_s}+
 \left(\frac{w_s}{d_s^2 t_s}-\frac{\mu}{d_s}\right)J^{\rm all}_{d_s}.
\end{equation}
Indeed the column of $V$ supported on this group has all its nonzero
entries equal to $T^{F(s)}$. Formula~\eqref{eq:entries} exhibits the
rationality of $W$. Its eigenvalue on the constant line of each group
is $w_s/(d_st_s)$ and on the orthogonal complement it is $\mu$. Thus
$W$ has exactly 762 negative eigenvalues.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $\rank X\le2$, equations~\eqref{eq:orth} and~\eqref{eq:W} give
\[
 \bra X W\ket X
 =m_{\bdry}(y)-\alpha m_{\inside}(y)+\delta Y^2+\mu E^2 .
\]
By Proposition~\ref{prop:sum} and $r^2\le8E^2+8\eta^2Y^2$, this is at least
\begin{equation}\label{eq:residual}
 \frac{\delta}{2}Y^2+\frac{\mu}{2}E^2+
 \bigl(A_0Y^2-2B_0YE+C_0E^2\bigr),
\end{equation}
where
\[
 A_0=\frac{\delta}{2}-127(400\eta+80000\eta^2),\quad
 B_0=127\cdot200,\quad
 C_0=\frac{\mu}{2}-127\cdot80000 .
\]
We have $A_0>4\cdot10^{-5}$, $C_0>4\cdot10^{14}$ and $B_0=25400$,
so $A_0C_0>B_0^2$. The parenthesis in~\eqref{eq:residual} is nonnegative.
Orthogonality and~\eqref{eq:sizes} give
\[
 \norm X_F^2=\sum_s d_st_s|y_s|^2+E^2
 \le 3\cdot10^{4368} Y^2+E^2 ,
\]
since $T^{2\cdot84}=10^{4368}$. This proves~\eqref{eq:margin}.
In particular $W$ is $2$-block-positive, meaning that its quadratic
form is nonnegative on all vectors of Schmidt rank at most two.

The form $H=V^*WV=\diag(w_s)$ from Section~\ref{sec:obstruction} gives
\begin{equation}\label{eq:pair}
 \Tr(WR)=\sum_s w_s
 =714-\frac{94}{100}\cdot762+\frac{1603}{10000}
 =-\frac{21197}{10000}.
\end{equation}
It follows that $\Tr(W\rho)=-21197/(10000N)<0$.
A decomposition into vectors of Schmidt rank at most two would give a
nonnegative sum of quadratic forms, a contradiction. The first system
has dimension three, hence $\SN(\rho)=3$. Local isometric embedding on
the second system preserves PPT and Schmidt number. Indeed neither the
embedding nor its adjoint can increase the ranks in a decomposition.
This proves the assertion for all $n\ge1524$.

In the original tensor product basis, write
$W=\sum_{i,j=0}^2 E_{ij}\otimes W_{ij}$, with $E_{ij}$
the matrix units of $M_3$. Define $\Phi(E_{ij})=W_{ij}$ and extend
complex linearly. For $v=\sum_{\ell=1}^2 f_\ell\otimes v_\ell$ and
$w=\sum_{\ell=1}^2 f_\ell\otimes w_\ell$, with $f_1,f_2$ the standard
basis of $\C^2$, direct expansion gives
\[
 \bra w(\id_2\otimes\Phi)(\ket v\bra v)\ket w
 =\bra z W\ket z,\qquad z=\sum_{\ell=1}^2\overline{v_\ell}\otimes w_\ell .
\]
These $z$ are exactly the vectors of Schmidt rank at most two.
Positivity on rank-one inputs suffices by spectral decomposition, so
$\Phi$ is $2$-positive. If $\Phi$ were the sum of a completely positive
map and a completely positive map precomposed with transposition, its
Choi matrix would have the form $P+Q^\Gamma$ with $P,Q\succeq0$.
Indeed the Choi matrix of a completely positive map is the image of
$\ket\Omega\bra\Omega$ under its amplification, where
$\Omega=\sum_{i=0}^2\ket{i,i}$. Then
$\Tr(WR)=\Tr(PR)+\Tr(QR^\Gamma)\ge0$, contradicting~\eqref{eq:pair}.
\end{proof}

\begin{remark}[The output dimension four]
Yang, Leung and Tang~\cite[Question~3.9 of the preprint]{YLT} asked specifically about
a $2$-positive indecomposable map $M_3\to M_4$. Winda~\cite{Winda}
reported an affirmative answer. A separate preprint by
Zhang~\cite[Theorem~1]{Zhang} asserts $\MP(3,4)=2$, which would exclude
such a map. We record the short test from~\cite[Sec.~VI and supplement]{Neko}
for the two public transcriptions of the proposed example.

Use one-based indices in this remark. In the transcription of
\cite[Eq.~(2)]{Winda}, read $x_i\overline{x_j}$ as $X_{ij}$.
The output corner on rows and columns $3,4$ is
\[
 \left.\psi(X)\right|_{\{3,4\}}=
 \begin{pmatrix}2\Tr X&-2X_{12}\\ -2X_{21}&\Tr X\end{pmatrix}.
\]
Thus the compression of the Choi matrix $C_\psi$ to
$\ket{1,3},\ket{2,4}$ is
\[
 \begin{pmatrix}
 (\psi(E_{11}))_{33}&(\psi(E_{12}))_{34}\\
 (\psi(E_{21}))_{43}&(\psi(E_{22}))_{44}
 \end{pmatrix}
 =\begin{pmatrix}2&-2\\-2&1\end{pmatrix}.
\]
The separate transcription of the displayed Choi matrix
\cite[p.~132]{Winda} has the same principal block at indices $3,8$.
This block has determinant $-2$. For every parameter both readings give
\[
 z=\ket{1,3}+\ket{2,4},\qquad \bra z C_\psi\ket z=2-2-2+1=-1.
\]
Since $z$ has Schmidt rank two, neither formula gives a $2$-positive map. This test
excludes only those formulas. Our proof is independent of any upper bound
in $3\times4$ and leaves the $3\times5$ question in~\cite{Zhang} open.
\end{remark}

\paragraph{Scope of the computation.}
The accompanying program \texttt{verify.py} generates the lattice,
checks~\eqref{eq:counts} and reconstructs every nonzero entry of the
partial transpose. It verifies positivity and ranks of the blocks,
evaluates~\eqref{eq:pair} and checks the constants in~\eqref{eq:residual}.
It also checks the two compressions in the remark.

The only polynomial positivity test is the one in the appendix.
The program computes all $36\,288$ leading minors in that test.
As a separate check of the change of basis it solves~\eqref{eq:real}
at the $9\times9$ rational interpolation nodes on each square and compares
the two sides of~\eqref{eq:convex}. Positivity follows from the coefficient
matrices. The reduction from complex coefficients, the control of shared
boundary sites and the extension to arbitrary matrices of rank at most
two are proved in the text.

\subsection*{Formalization}
The Lean~4 archive proves Lemmas~1--3, Proposition~1 and Theorem~1.
In particular, it proves $\MP(3,n)=3$ for every $n\ge1524$ and
constructs the $2$-positive indecomposable map $M_3\to M_{1524}$.
The proof of Lemma~2 checks positive definiteness on all 64 squares
by integer elimination. It needs only the signs of the pivots.
The floors of the minima in the appendix are computed separately
by \texttt{verify.py} and are not used in the Lean proof.

\newpage
\appendix
\section{An integer certificate for the boundary estimate}\label{sec:bernstein}

It remains to prove $G(x,y)\succ0$ on $[0,1]^2$ in~\eqref{eq:gram}.
We use the Bernstein basis of degree eight,
$\beta_r(u)=\binom8r u^r(1-u)^{8-r}$. These functions are nonnegative
on $[0,1]$ and sum to one. Hence it suffices to certify positivity of
the coefficient matrices in this basis on each of a collection of
smaller squares. The subdivision below uses eight intervals per axis.

For $a=0,\ldots,7$ and $0\le r,i\le8$, let
\begin{equation}\label{eq:conversion}
 L=\lcm\limits_{0\le k\le8}\binom8k=280,\qquad
 C_a(r,i)=8^{8-i}\sum_{k=0}^{\min(i,r)}
 \binom ik a^{i-k}\binom rk \frac{L}{\binom8k},
\end{equation}
with $0^0=1$. The binomial theorem gives
$u^k=\sum_{r=k}^8\beta_r(u)\binom rk/\binom8k$.
Expanding $((a+u)/8)^i$ now gives the coefficients
$C_a(r,i)/(8^8L)$. Applying this identity in both variables, put
\begin{equation}\label{eq:matrices}
 M_{abrs}=\sum_{i,j=0}^8 C_a(r,i)C_b(s,j)G_{ij},\qquad
 S=(8^8L)^2 .
\end{equation}
For $0\le a,b\le7$ and $u,v\in[0,1]$ we have
\begin{equation}\label{eq:convex}
 G\left(\frac{a+u}{8},\frac{b+v}{8}\right)
 =\sum_{r,s=0}^8\beta_r(u)\beta_s(v)\frac{M_{abrs}}{S}.
\end{equation}

\paragraph{Finite calculation.}
For a matrix $M$ write $D_k(M)$ for its leading principal minor of order
$k$, in the free-site order of Lemma~\ref{lem:local}. The table gives
$m_k=\big\lfloor\min_{a,b,r,s}D_k(M_{abrs})/S^k\big\rfloor$.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
$m_k$ & 100 & 10000 & 316914 & 31691446 & 356577484 & 4036757481 & 33100794170\\
\bottomrule
\end{tabular}
\end{center}
Here are the steps to reproduce the table using only integers.
Initialize the $G_{ij}$ to zero. For each site $t\in J$ and free sites
$f,g\in A$ with $d_{tf}d_{tg}\ne0$, add $\omega_t d_{tf}d_{tg}$ to
the $(f,g)$ entry of $G_{ij}$ at $(i,j)=f+g-2t$. This is precisely
the expansion of~\eqref{eq:kernel} in~\eqref{eq:gram}. Form the
$8^2\cdot9^2=5184$ matrices in~\eqref{eq:matrices}.

For each matrix start with $q=1$ and successively take the first pivot
$p$ of the current matrix. Record $p$, require $p>0$, and perform
\[
 \begin{pmatrix}p&v^{\mathsf T}\\ v&H\end{pmatrix}
 \ \longmapsto\ \frac{pH-vv^{\mathsf T}}{q},
 \qquad q\ \longleftarrow\ p ,
\]
using the old $q$ in the division. To see why the divisions are exact,
after $k$ steps the remaining matrix is $D_k$ times the Schur complement
of the initial leading block of size $k$, with $D_0=1$. Its first entry
is $D_{k+1}$ by the block determinant formula. Taking its Schur
complement and rescaling by $D_{k+1}/D_k$ gives the displayed update.
The resulting entries are bordered minors of the original integer matrix.
This proves the assertion by induction.

All seven minima in the table are positive. Sylvester's criterion and
the convex combination~\eqref{eq:convex} prove strict positivity on all
64 closed squares, including their common edges. This completes the
proof of the boundary estimate.

\newpage
\section*{Acknowledgments}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.

\end{document}